\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Unconditional Rayleigh Asymptotic Completeness and the Singular Monopole Transition for Confined Massless Nelson Models},pdfauthor={Qian Peng and Peiwei Wu}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\cH}{\mathcal H}
\newcommand{\cF}{\mathcal F}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cB}{\mathcal B}
\newcommand{\cW}{\mathcal W}
\newcommand{\cS}{\mathcal S}
\newcommand{\cR}{\mathcal R}
\newcommand{\cL}{\mathcal L}
\newcommand{\cE}{\mathcal E}
\newcommand{\hh}{\mathfrak h}
\newcommand{\kk}{\mathfrak k}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Hf}{H_{\mathrm f}}
\newcommand{\Hm}{H_{\mathrm m}}
\newcommand{\dg}{\mathrm d\Gamma}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\wtW}{\widetilde{\mathcal W}}
\newcommand{\ax}{\langle X\rangle}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Ran}{Ran}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Pois}{Pois}

\title{Unconditional Rayleigh Asymptotic Completeness and the Singular Monopole Transition for Confined Massless Nelson Models}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\begingroup
\let\TitleSize\LARGE
\renewcommand{\LARGE}{\TitleSize\bfseries}
\maketitle
\endgroup
\begin{abstract}
Theorem A establishes unconditional Rayleigh asymptotic completeness for confined massless Nelson models, and Theorem B identifies the singular monopole transition.
We consider finitely many particles bound to a fixed center and coupled at arbitrary strength to a scalar field in three dimensions.
The form factor has radial power $\gamma>-1$ and total charge $Q$.
If $\gamma>-1/2$ or $Q=0$, every state below ionization scatters into bound states and free bosons.
The bound-state space includes all stable excited states below the threshold.
We impose no smallness condition, Fermi golden rule, or initial boson-number bound.
A transfer isometry $J=\Gamma(j)$ separates outgoing soft modes without controlling their number.
A three-copy pullback then gives trace-norm compactness of the remaining physical states.
For $Q\ne0$ and $-1<\gamma\le-1/2$, there are no Fock eigenstates and the spectrum below ionization is purely absolutely continuous.
After restriction to channel energies below ionization, the Weyl-modified wave operator maps onto this spectral subspace.
For every normalized state in it and $0<\alpha<1$, the boson count in $|k|<t^{-\alpha}$ approaches a time-dependent Poisson law in total variation.
At $\gamma=-1/2$ the Poisson parameter is $8\pi Q^2(1-\alpha)\log t+O(1)$.
For $-1<\gamma<-1/2$ it grows as a positive power of time.
\end{abstract}

\section{Introduction}\label{sec:intro}

How much radiation can escape from a bound system at arbitrarily small
energy cost? A bound on field energy allows a large population of soft
bosons, even a state with infinite mean number. For the massless Nelson
model a second issue arises. A nonzero scalar charge can force a cloud
whose static displacement lies outside the one-boson Hilbert space.
These two effects call for different scattering constructions.

Consider, for instance, a harmonically confined particle with coupling
$q|k|^{-1/2}\chi(k)e^{-ik\cdot x}$, where $\chi$ is smooth, compactly
supported and equal to one near zero. For $q\ne0$ the ordinary
bound-state channel is empty. The number of bosons with
$|k|<t^{-\alpha}$, $0<\alpha<1$, escapes to infinity in probability,
although their coherent energy tends to zero. Add a fixed charge $-q$
at the origin. The source now contains $e^{-ik\cdot x}-1$, and ordinary
Rayleigh scattering is complete on the whole Hilbert space. This
comparison holds for arbitrarily large finite $|q|$. Harmonic confinement gives an
infinite ionization threshold by the lower bound in
Section~\ref{sec:forms}.

\subsection*{Related work}
Nelson's scalar field Hamiltonian~\cite{Nelson} is the starting point
for the model considered here. The spectral theory of confined
matter interacting with a quantized field was developed in particular
by Bach, Fr\"ohlich and
Sigal~\cite{BFS}. In the massive case Derezi\'nski and G\'erard~\cite{DG}
developed geometric scattering methods and Ammari~\cite{Amm} proved
completeness for the renormalized Nelson model. Fr\"ohlich, Griesemer
and Schlein treated Rayleigh scattering with a boson mass or an
infrared cutoff~\cite{FGS02}, retaining an infrared cutoff for
dynamical nuclei~\cite{FGS07}.

Without such a cutoff, G\'erard~\cite{Gerard02} proved geometric
asymptotic completeness on spaces defined by propagation conditions.
An additional positive-commutator estimate identifies the asymptotic
vacua on those spaces with bound states.
The conditional results of Faupin and Sigal~\cite{FS} bring out
the role of number bounds. For the massless Nelson model, Griesemer
and Ku{\ss}maul~\cite[Theorem~1.1]{GK26} characterize scattering of
each state in an energy interval $[E,\lambda)$ below ionization by
decay of the probability of $N\ge m$ as $m,t\to\infty$. They assume
small coupling, $\mu>1/2$ in their convention, and no eigenvalues
between the ground energy $E$ and $\lambda$. Their one-sided Fourier
estimate~\cite[Lemma~3.4]{GK26} controls a tail of the form factor
in an extended field. In Section~\ref{sec:propagate} we translate
one marked coordinate on the full line. The lower spectral edge of
the missing space supplies the vanishing endpoint for backward
propagation. We then estimate the probability of retaining even one
very soft boson after transfer, allowing all stable excited levels.

In a preprint dated December 18, 2026, Fuda and Sasaki report
completeness below ionization for a Pauli--Fierz Hamiltonian with
minimally coupled polarized photons and Coulomb matter. Their argument
uses the lower edge of a missing subspace and separates dyadic bands
according to the direction of propagation~\cite[pp.~4--5]{FudaSasaki}.
The scalar interaction here falls outside their theorem. We identify
the common isometry in Section~\ref{sec:transfer} and prove the
propagation, comparison and compactness estimates for this model below.

The absence of eigenvectors in infrared singular field models has a
substantial history, including the work of Arai, Hirokawa and
Hiroshima~\cite{AHH}. Derezi\'nski~\cite{vH} analyzed solvable forced
fields. For the critical scalar Nelson model under stronger confinement
assumptions, Derezi\'nski and G\'erard~\cite[\S\S~2.2, 2.5--2.8]{DGIR}
verify their hypotheses in Lemma~2.2. They construct the limits of
the time-dependent dressing and its adjoint in Theorem~2.10 and prove
covariance in Theorem~2.11. Their coherent wave operators have the
shifted free generator in (2.13). Exhaustion by the coherent sector
is their Conjecture~2.8, with a regular counterpart in Conjecture~2.4.

In the mobile model the displacement can depend on velocity, as in
Pizzo's construction~\cite{Pizzo}. A fixed binding center allows us
to isolate a single scalar monopole. For this class we prove
unconditional ordinary completeness in the regular or neutral case.
For a singular monopole we prove surjectivity of the modified channel
below ionization and a total-variation law for the physical count in
a shrinking ball, for every state in that spectral subspace.

\subsection*{Strategy}
Suppose a reducing subspace is missing from the ordinary channel.
Near its lower spectral edge, the asymptotic annihilation kernel takes values in
the missing space, so it vanishes on annuli above the width of the edge interval.
This observation yields compactness in one marked momentum variable
on each fixed positive annulus. It leaves open what happens on the
infinitely many shells below the interval width.

On those shells we transfer the outward part to an auxiliary Fock
space by an isometry $J=\Gamma(j)$. Its comparison with the dynamics
is uniform in the number of transferred bosons. The physical marginal
has almost the original upper energy bound and almost no component in
the known channel. A second isometry splits a smooth momentum window
and its two tails into three copies. Pulling a finite-dimensional
space back through this isometry gives a trace-norm limit of physical
marginals. Its support would supply an eigenstate in the missing
subspace.

For a singular monopole we compensate the source at scale $b$ and
compare the two dynamics by a time-dependent Weyl operator. The two
limits act on different spaces. In particular, existence of the
adjoint limit leaves open whether its value belongs to the ordinary
channel of the compensated Hamiltonian. We first identify a common
modified range for all $b$. Taking the time limits at fixed $b$
expresses the distance to this range as a distance to the compensated
channel. A continuous energy filter then makes the latter distance
tend to zero as $b\downarrow0$. The former is independent of $b$.

Section~\ref{sec:results} states the two theorems. Sections~\ref{sec:forms}
through~\ref{sec:propagate} develop the estimates for a marked boson.
The transfer and pullback occupy Sections~\ref{sec:transfer}
and~\ref{sec:compact}. Section~\ref{sec:number} examines number
moments, and Section~\ref{sec:singular} proves the singular transition.

\section{Hamiltonian and main results}\label{sec:results}

Let $X=(x_1,\ldots,x_M)\in\R^{3M}$ be the positions of finitely many
moving particles of masses $0<m_i<\infty$, and set $p_i=-i\nabla_{x_i}$.
The matter space is $L^2(\R^{3M};\mathbb C^d)$ with $d<\infty$.
One can restrict to a permutation symmetry preserved by all data.
The real potential $V$ is locally integrable and $V_-$ is infinitesimally
form bounded relative to $\sum_i p_i^2/(2m_i)$. In particular a positive
confining potential is allowed. Write
\[
 \hh=L^2(\R^3,\mathrm d^3k),\qquad \cF=\Gamma_s(\hh),\qquad
 \cH=\cH_{\mathrm m}\otimes\cF,\qquad r=|k|,\qquad \Hf=\dg(r).
\]
Here $\cH_{\mathrm m}$ denotes the matter space and $\Omega$ the Fock
vacuum. We use the inner product antilinear in its first entry and
$[a(h),a^*(f)]=\langle h,f\rangle$. Put
$\phi(h)=a^*(h)+a(h)$ and $W(h)=\exp(a^*(h)-a(h))$.
Tensor identities are suppressed where the factors are clear.

Our Hamiltonian and its scalar form factor are
\begin{equation}\label{eq:model}
 \begin{aligned}
 H&=\Hm+\Hf+\phi(F_X),\qquad
 \Hm=\sum_{i=1}^M\frac{p_i^2}{2m_i}+V(X),\\
 F_X(k)&=r^\gamma\chi(k)\sum_i q_i e^{-ik\cdot x_i},
 \qquad \gamma>-1,\qquad Q=\sum_i q_i .
 \end{aligned}
\end{equation}
The finite sum in $F_X$ may also include fixed sources. All $q_i$ are
real and finite. We take $\chi\in C_c^\infty(\R^3)$ equal to one on
a neighborhood of zero. No normalization constant is included in
$\mathrm d^3k$ or $\phi$. We use the closed form $q_H$ constructed in
Section~\ref{sec:forms}. Define
\begin{equation}\label{eq:threshold}
 \Sigma=\lim_{R\to\infty}\inf
 \{q_H[u]:u\in\cQ,\ \|u\|=1,\ u=0\text{ for }|X|<R\}.
\end{equation}
The exterior infima are increasing, and $\Sigma$ can be infinite.
Write $P_L=\ind_{(-\infty,L]}(H)$ for $L<\Sigma$ and
$P_{<}=\ind_{(-\infty,\Sigma)}(H)$. Let $\cB$ be the closed span of
\emph{all} eigenvectors with eigenvalues below $\Sigma$ and set
$H_{\cB}=H|_{\cB}$. For a set $I$ of radii let
$N_I=\dg(\ind_{\{r\in I\}})$, with $N_{<a}=N_{(0,a)}$ and
$N=\dg(1)$.

\begin{mainthm}[Ordinary Rayleigh completeness]\label{thm:A}
Suppose $\gamma>-1/2$ or $Q=0$. For either time direction the rule
\begin{equation}\label{eq:ordinary}
 \cW_\pm(\varphi\otimes W(h)\Omega)
  =\lim_{t\to\pm\infty} e^{itH} W(e^{-itr}h)e^{-itH}\varphi
\end{equation}
defines an isometry from $\cB\otimes\cF$ into $\cH$. It intertwines
$H_{\rm ch}=H_{\cB}\otimes1+1\otimes\Hf$ with $H$, and
\begin{equation}\label{eq:ontoA}
 \cW_\pm\ind_{(-\infty,\Sigma)}(H_{\rm ch})(\cB\otimes\cF)
   =P_{<}\cH .
\end{equation}
The couplings may be arbitrarily large. The result requires neither a
Fermi golden rule nor any a priori boson-number hypothesis.
\end{mainthm}

In particular the vacuum channel includes all degeneracies. Selecting a
single bound state could lose even an uncoupled internal degree of
freedom. The statement concerns the strict subthreshold space.
Whether that space is nonzero is a separate binding question.

For the second theorem choose a real smooth $\zeta$ on $[0,\infty)$,
equal to one on $[0,1]$ and zero on $[2,\infty)$. For $b>0$ small set
\begin{equation}\label{eq:split}
 \begin{aligned}
 g_b&=Q r^\gamma\chi(k)\zeta(r/b),\qquad
 f_b=g_b/r,\qquad c_b=\|g_b/\sqrt r\|^2,\\
 R_{b,X}&=F_X-g_b,\qquad
 U_b(X)=c_b-2\operatorname{Re}\langle F_X,f_b\rangle,\\
 H_b&=\Hm+\Hf+\phi(R_{b,X})+U_b(X).
 \end{aligned}
\end{equation}
The pairing in $U_b$ is the integral of $\overline{F_X}f_b$, absolutely
convergent by weighted Cauchy--Schwarz. Use $\cB_b$ and $\cW_{b,\pm}$
for the bound space and ordinary channels of $H_b$. Define
\begin{equation}\label{eq:modifier}
 \begin{aligned}
 M_b(t)&=\exp\left(-i\int |f_b(k)|^2\sin(tr)\dd^3k\right)
                 W\big((e^{-itr}-1)f_b\big),\\
 K_b&=\Hf+\phi(g_b)+c_b,\qquad
 \widetilde H_{{\rm ch},b}=H_b|_{\cB_b}\otimes1+1\otimes K_b .
 \end{aligned}
\end{equation}
The same notation $M_b(t)$ denotes its action on the physical field
or on the free channel factor.

When comparing two compensation scales in the counting law, fix
$b,c>0$ first. Choose $r_\chi>0$ with $\chi=1$ for $r<r_\chi$.
The two parameters agree once $|t|^{-\alpha}<\min\{b,c,r_\chi\}$.
The starting time may depend on both scales and on $\alpha$.

\begin{mainthm}[Singular scalar monopole]\label{thm:B}
Let $Q\ne0$ and $-1<\gamma\le-1/2$. The Hamiltonian $H$ has no Fock
eigenvectors. Its restriction to $P_{<}\cH$ is purely absolutely
continuous. The compensated Hamiltonian $H_b$ has threshold $\Sigma$
and satisfies the conclusion of Theorem~\ref{thm:A}. The limits
\begin{equation}\label{eq:modified}
 \wtW_{b,\pm}v=\lim_{t\to\pm\infty}
 e^{itH}M_b(t)e^{-itH_b}\cW_{b,\pm}v,\qquad v\in\cB_b\otimes\cF ,
\end{equation}
are isometries intertwining $\widetilde H_{{\rm ch},b}$ with $H$.
Writing $\wtW_b=\wtW_{b,+}$ in the outgoing case, one has
\begin{equation}\label{eq:ontoB}
 \wtW_{b,\pm}\ind_{(-\infty,\Sigma)}(\widetilde H_{{\rm ch},b})
      (\cB_b\otimes\cF)=P_{<}\cH .
\end{equation}

For every unit vector $u\in P_{<}\cH$, $0<\alpha<1$ and $t\to+\infty$,
let $\mathbb P_t$ be the law of $N_{<t^{-\alpha}}$ in $e^{-itH}u$.
Then
\begin{equation}\label{eq:law}
 \begin{aligned}
 \sup_{A\subset\mathbb N_0}|\mathbb P_t(A)-\Pois(\mu_t)(A)|&\longrightarrow0,\\
 \mu_t&=\int_{r<t^{-\alpha}}2(1-\cos(tr))|f_b(k)|^2\dd^3k .
 \end{aligned}
\end{equation}
For large $t$ this parameter is independent of $b$ and satisfies
\begin{equation}\label{eq:growth}
 \mu_t=
 \begin{cases}
 8\pi Q^2(1-\alpha)\log t+O(1), &\gamma=-1/2,\\
 8\pi Q^2(I_\gamma+o(1))t^{-(2\gamma+1)}, &-1<\gamma<-1/2,
 \end{cases}
\end{equation}
where $I_\gamma=\int_0^\infty(1-\cos v)v^{2\gamma}\dd v$ in the
second case. The count diverges in probability. The incoming law
holds with $|t|$ in place of $t$.
\end{mainthm}

When $P_{<}\ne0$, Theorem~\ref{thm:A} implies $\cB\ne0$ in the
regular regime. In the singular regime the ordinary channel is empty
even when $P_{<}\ne0$. Thus the change of channel at $\gamma=-1/2$
for $Q\ne0$ is exact.

The parameter in~\eqref{eq:law} belongs to the approximating law.
Total variation controls bounded tests and does not imply convergence
of the physical first moment. This distinction is essential for
general Fock data.

\section{Forms, localization and a marked boson}\label{sec:forms}

We use the spectral theorem, the representation theorem for closed
semibounded forms and elementary Fourier analysis in the conventions
of~\cite{RS}. We give the field identities and the localization
argument, since both will be used on entire spectral subspaces.

\subsection{Field conventions and form domain}

The exponential vector $\cE(f)$ has components $f^{\otimes n}/\sqrt{n!}$.
The series gives $\langle\cE(f),\cE(g)\rangle=e^{\langle f,g\rangle}$.
Differentiation at zero and polarization give totality, also for $f$
in a dense linear subspace. In these conventions
\begin{align}
 (a(k)u)_n(k_1,\ldots,k_n)&=\sqrt{n+1}\,u_{n+1}(k,k_1,\ldots,k_n),
       \label{eq:sector}\\
 W(h)\cE(f)&=e^{-\|h\|^2/2-\langle h,f\rangle}\cE(f+h).
       \label{eq:exponential}
\end{align}
Indeed $a(h)=\int\overline{h(k)}a(k)\dd^3k$ has eigenvalue
$\langle h,f\rangle$ on $\cE(f)$. The second formula preserves inner
products, has inverse $W(-h)$ and has the stated generator on
differentiating $W(th)$ at $t=0$. It implies
\begin{equation}\label{eq:weyl}
 W(h)W(f)=e^{-i\operatorname{Im}\langle h,f\rangle}W(h+f).
\end{equation}
For a contraction $j$, $\Gamma(j)$ acts by $j^{\otimes n}$ in degree
$n$. An isometry thus lifts to an isometry. A direct sum of one-boson
spaces gives a tensor product of Fock spaces by factoring exponential
vectors. The operator $\dg(a)$ sums the one-body operator $a$ over
the legs of each sector and is zero in degree zero.

For $Zu(k)=a(k)u$, the sector formula, Cauchy--Schwarz and the
commutation relation give
\begin{align}
 \int r\|Zu(k)\|^2\dd^3k&=\|\Hf^{1/2}u\|^2,\label{eq:energy}\\
 \|a(h)u\|&\le\|h/\sqrt r\|\,\|\Hf^{1/2}u\|,\qquad
 \|a^*(h)u\|^2=\|a(h)u\|^2+\|h\|^2\|u\|^2.\label{eq:fields}
\end{align}
The unweighted integral in~\eqref{eq:energy} equals
$\|N^{1/2}u\|^2$, possibly infinite. On a positive annulus $Z$ always
takes field form vectors to square-integrable kernels.

The three radial tests for an uncompensated source at zero are
\[
 \begin{array}{c|c|c}
 \text{quantity}&\text{radial integral up to a constant}
       &\text{condition for finiteness}\\ \hline
 \rule{0pt}{14pt}\|F_X\|^2&\int_0^1 r^{2\gamma+2}\dd r&\gamma>-3/2\\
 \|F_X/\sqrt r\|^2&\int_0^1 r^{2\gamma+1}\dd r&\gamma>-1\\
 \|F_X/r\|^2&\int_0^1 r^{2\gamma}\dd r&\gamma>-1/2
 \end{array}
\]
The first two upper bounds are uniform in $X$. For $Q=0$, subtracting
one inside each phase gives an extra $r\ax$ in the amplitude, where
$\ax=(1+|X|^2)^{1/2}$. The distinction between the last two rows
explains the interval in Theorem~\ref{thm:B}.

Apply~\eqref{eq:fields} pointwise in $X$. The interaction form in
absolute value is at most
\[
 2\sup_X\|F_X/\sqrt r\|\,\|u\|\|\Hf^{1/2}u\|.
\]
Absorbing a small multiple of the field energy and using the
infinitesimal bound for $V_-$ gives a closed lower bounded form on
\[
 \cQ=\bigcap_i D(p_i)\cap D(V_+^{1/2})\cap D(\Hf^{1/2}).
\]
Indeed the sum of the nonnegative forms is complete in its graph
norm, and after a constant shift the perturbed norm is equivalent.
We choose $C_0$ so that $H+C_0\ge1$ and write
\begin{equation}\label{eq:formnorm}
 \begin{aligned}
 \|u\|_{\cQ}^2&=\|(H+C_0)^{1/2}u\|^2\\
 &\asymp\|u\|^2+\sum_i\|p_i u\|^2+\|V_+^{1/2}u\|^2+\|\Hf^{1/2}u\|^2 .
 \end{aligned}
\end{equation}
These arguments also allow a bounded real matter potential and
replacement of $F_X$ by $R_{b,X}$ for fixed $b$. We use expectations
of semibounded operators on form vectors in the form sense.

\subsection{Localization at a fixed center}

\begin{lemma}\label{lem:loc}
For $L<\Sigma$ and every integer $m\ge0$,
\begin{equation}\label{eq:loc}
 \|\ax^m P_L\|_{\cH\to\cQ}<\infty .
\end{equation}
\end{lemma}
\begin{proof}
Choose $\delta>0$ with $L+5\delta<\Sigma$. Let
$\eta_0^2+\eta_1^2=1$ be a smooth real partition in $X$, with
$\eta_0$ supported inside $2R$, $\eta_1$ supported outside $R$ and
gradients $O(R^{-1})$. Expanding the kinetic form gives
\[
 q_H[u]=\sum_{j=0}^1 q_H[\eta_j u]
   -\sum_{i,j}\frac{\|(\nabla_i\eta_j)u\|^2}{2m_i}.
\]
For large $R$ the exterior term has lower bound
$(L+4\delta)\|\eta_1u\|^2$ and the gradient error is at most
$\delta\|u\|^2$. Hence $K=H+B\ge L+3\delta$ for
$B=C_1\ind_{\{|X|\le2R\}}$ with $C_1$ large.

For $G=a\min(\ax,M')$ the real part of the conjugated form for
$e^G K e^{-G}$ equals the form of
$K-\sum_i|\nabla_i G|^2/(2m_i)$. This follows by the product rule
for bounded Lipschitz multipliers. Fix $a>0$ small enough that the
lower bound is $L+2\delta$, uniformly in $M'$. Differentiating the
squared norm along $e^G e^{-sK}e^{-G}$ gives the bound
$e^{-s(L+2\delta)}$ on its operator norm. Positive times suffice for
the differentiation by the spectral theorem, and continuity gives
the estimate down to zero. Integration of the derivative of
$e^{-sK}e^{sH}P_L$ gives
\[
 P_L=\int_0^\infty e^{-sK}B e^{sH}P_L\dd s .
\]
Since $\|e^G B\|$ is uniformly bounded, so are $\|e^G P_L\|$ and
$\|e^G HP_L\|$. For $u=P_Lu$ we also have
\[
 q_H[e^G u]=\operatorname{Re}\langle e^G u,e^G Hu\rangle
       +\sum_i\frac{\|(\nabla_i G)e^G u\|^2}{2m_i}.
\]
Thus $e^G P_L$ is uniformly bounded into $\cQ$. Weak compactness and
monotone convergence as $M'\to\infty$ give the same bound with
$G=a\ax$. Multiplication by $\ax^m e^{-a\ax}$ preserves $\cQ$,
which proves~\eqref{eq:loc}.
\end{proof}

This use of all moving coordinates is essential. For jointly
translation-invariant matter and field, translating compact matter
trials together with their field takes them outside every ball at
the same energy. Matter cutoffs approximate form vectors by
\eqref{eq:formnorm}. Then $\Sigma=\inf\sigma(H)$, so no statement
about freely moving bound clusters follows from this threshold.

\subsection{Two dynamical identities}\label{sec:marked}

We explain the form differentiations used below. The spectral theorem
makes $e^{-itH}u$ continuous in $\cQ$ and differentiable in the form
dual $\cQ^*$ for $u\in\cQ$. The same holds for $\Hf$ on this scale
by~\eqref{eq:formnorm}, and for the extended spaces used below.
For a fixed map bounded on Hilbert spaces which, together with its
adjoint, preserves the corresponding form domains, the product rule
in a matrix element follows by pairing the increment of either
curve with the other curve at an endpoint. In particular if the
middle map evolves freely, one can put both curves in the free
interaction picture. The free terms then cancel. All estimates on
the resulting integrands will be in Hilbert norm.

For $h$ smooth on a compact positive annulus and zero off it, put
$h_t=e^{-itr}h$, $u_t=e^{-itH}u$. The identities on exponential
vectors extend by~\eqref{eq:fields} and form density to
\begin{equation}\label{eq:translate}
 W(h)^*H W(h)=H+\phi(rh)+\|\sqrt r h\|^2+
                      2\operatorname{Re}\langle F_X,h\rangle .
\end{equation}
For clarity, on field form vectors $W(h)^*a(k)W(h)=a(k)+h(k)$,
so~\eqref{eq:energy} gives the free part of this formula.
Truncating sectors and one-boson energies, then polarizing products
of one-boson vectors, gives the required form density. The translation
also proves strong form continuity of $W(zh)$ in $z$ by the sector
formula and density. Using
$W(h_t)=e^{-it\Hf}W(h)e^{it\Hf}$ gives
\begin{equation}\label{eq:Wderivative}
 \frac{\mathrm d}{\mathrm dt}\big(e^{itH}W(h_t)e^{-itH}\big)u
   = i e^{itH} W(h_t)\,2\operatorname{Re}\langle F_X,h_t\rangle u_t .
\end{equation}
For each fixed $h$ the multiplier is bounded uniformly in $t$ and $X$.
The integrated identity therefore extends to all Hilbert vectors.
It will also be useful for singular couplings.

Let $I$ be a compact subinterval of $(0,\infty)$ and let $Z_I$ be the
restriction of $Z$ to $r\in I$. On the output space of kernels put
$\cL=H+r$, with $H$ acting on the unmarked factors. We have
\begin{equation}\label{eq:mild}
 Z_I u_t=e^{-it\cL}Z_Iu
       -i\int_0^t e^{-i(t-v)\cL}\ind_I(r) F_X(k)u_v\dd v,
       \qquad u\in\cQ .
\end{equation}
Here is a weak derivation that does not require a number moment.
For $u$ in a bounded spectral interval, $y\in D(H)$ and $W=W(zh)$,
\[
 \langle Hy,Wu\rangle-\langle y,WHu\rangle
 =\big(q_H(W\,\cdot,W\,\cdot)-q_H\big)(W^*y,u).
\]
Take the coefficient of $\bar z$ at zero by two real derivatives.
On the left $Hu\in\cQ$. On the right the translated form difference
has zero constant term, so only continuity of $W^*y$ in $\cQ$ is
needed. Formula~\eqref{eq:translate} yields
\[
 \langle y,a(h)Hu\rangle-\langle Hy,a(h)u\rangle
  =\langle y,(a(rh)+\langle h,F_X\rangle)u\rangle .
\]
On bounded spectral data both $u$ and $Hu$ belong to $\cQ$.
Since $\inf I>0$, \eqref{eq:energy} puts $Z_Iu$ and
$z=Z_IHu-\ind_I(r)F_X(k)u$ in the kernel Hilbert space.
The preceding identity reads
$\langle\cL Y,Z_Iu\rangle=\langle Y,z\rangle$ for simple tensor
tests $Y=h\otimes y$. Their span is a graph core for $\cL$ on the
annulus since $r$ is bounded there. Thus
$Z_Iu\in D(\cL^*)=D(\cL)$ and $\cL Z_Iu=z$.
Now $u_t$ is differentiable in $\cQ$ on these data, so
$i\partial_t Z_Iu_t=\cL Z_Iu_t+\ind_I(r)F_X(k)u_t$.
Variation of constants gives~\eqref{eq:mild}. Spectral truncation
in $\cQ$ and~\eqref{eq:energy} remove the spectral restriction.
Taking norms and exhausting the positive radii gives, in both
time directions,
\begin{equation}\label{eq:Npersist}
 \|N^{1/2}u_t\|\le\|N^{1/2}u\|+
             |t|\sup_X\|F_X\|\,\|u\|,
 \qquad u\in\cQ\cap D(N^{1/2}).
\end{equation}
In particular finiteness of the mean number persists at finite times,
and so does infiniteness by reversing time.

\section{Ordinary channels and the lower spectral edge}\label{sec:channel}

\subsection{Existence and covariance}

For smooth $h$ supported in a compact positive annulus, radial
integration by parts yields, for every integer $m\ge0$,
\begin{equation}\label{eq:hard}
 |\langle F_X,h_t\rangle|
  \le C_{h,m}\ax^m(1+|t|)^{-m}.
\end{equation}
Any fixed source positions enter only the constant. This bound also
holds for the residual $R_{b,X}$ at fixed $b$. By~\eqref{eq:loc}
and~\eqref{eq:Wderivative}, $e^{itH}W(h_t)e^{-itH}P_L$ has a limit
as $t\to+\infty$, with a remainder decreasing faster than every
power of $t$. This argument has used only positive annuli.

If $f_j\rightharpoonup0$ in $\hh$ and $\|f_j\|^2\to a$, then
\begin{equation}\label{eq:weakweyl}
 W(f_j)\rightharpoonup e^{-a/2}1
\end{equation}
in the weak operator topology, by~\eqref{eq:exponential} and density.
In particular $h_t\rightharpoonup0$ for every $h\in\hh$ by the
Riemann--Lebesgue lemma in the radial variable. For eigenvectors
$\varphi,\psi$, the limiting inner product of the approximants
in~\eqref{eq:ordinary} for tests $h,f$ is therefore
\[
 \langle\varphi,\psi\rangle\,
       e^{i\operatorname{Im}\langle h,f\rangle-\|h-f\|^2/2}.
\]
For different eigenvalues the scalar product is zero, so the
oscillating relative phase multiplies a quantity tending to zero.
This gives exactly the tensor product inner product. The same
calculation with two tests on one eigenvector bounds the limiting
norm error upon approximating $h$ by smooth annular tests. Linearity,
density and unitarity at fixed $h$ extend~\eqref{eq:ordinary} to all
$h\in\hh$ and $\varphi\in\cB$, and give the isometry on the tensor
product.

Shifting time in the limit gives
$e^{-isH}\cW_+=\cW_+e^{-isH_{\rm ch}}$. In particular the full
closed range $\cS=\Ran\cW_+$ reduces $H$. We retain this range even
at high channel energies. The Weyl relations first on coherent
products and then density give, for all $f\in\hh$ and channel
vectors $v$,
\begin{equation}\label{eq:cov}
 \|W(f_t)e^{-itH}\cW_+v
   -e^{-itH}\cW_+(1\otimes W(f))v\|\longrightarrow0 .
\end{equation}

\subsection{Energy carried by a marked boson}

Write $\cR=\cS^\perp$. If~\eqref{eq:ontoA} fails, then
$\lambda=\inf\sigma(H|_{\cR})<\Sigma$. Fix $\lambda<L<\Sigma$.
For $0<d<L-\lambda$ consider
\begin{equation}\label{eq:edge}
 u\in\cR\cap\ind_{[\lambda,\lambda+d]}(H)\cH,\qquad \|u\|=1.
\end{equation}

\begin{lemma}\label{lem:edge}
On each compact positive annulus $I$ the weak limit
\[
 Z_{+,I}u=\mathop{\mathrm{w\!-\!lim}}_{t\to\infty}
                  e^{it\cL}Z_I u_t
\]
exists for $u\in P_L\cH$. If $u$ satisfies~\eqref{eq:edge} and
$\inf I>d$, then $Z_{+,I}u=0$.
\end{lemma}
\begin{proof}
Smearing the interaction picture of~\eqref{eq:mild} against $h$
smoothly supported in the annulus gives
\[
 e^{itH}a(h_t)u_t
   =a(h)u-i\int_0^t e^{ivH}\langle h_v,F_X\rangle u_v\dd v.
\]
The integral converges in norm by~\eqref{eq:loc} and~\eqref{eq:hard}.
The uniform bound on the whole marked kernel from~\eqref{eq:energy}
extends these limits by density to a bounded weak limit on the
annulus. A shift of time gives
$Z_{+,I}e^{-isH}u=e^{-is\cL}Z_{+,I}u$.

We claim that for $u\in\cR\cap P_L\cH$ the physical values of
$Z_{+,I}u$ belong to $\cR$. Take $y\in\cS$ with bounded spectral
support. Applying~\eqref{eq:cov} to the adjoint Weyl operator gives
$\langle y_t,W(zh_t)u_t\rangle\to0$ for each complex $z$.
Both real derivatives at zero tend to zero as well. Indeed, along
either axis let $A_t$ be the skew generator, corresponding to $h_t$
or $ih_t$. The modulus of the scalar second derivative is at most
$\|A_ty_t\|\|A_tu_t\|$ by moving one generator to the left. This is
uniform in $t$ by~\eqref{eq:fields} and conservation of the form
norm. Thus the error in a difference quotient of step $\delta$ is
$O(|\delta|)$ uniformly in time. The two first derivatives separate
$a(h_t)$ from $a^*(h_t)$. Density in $\cS$ proves the claim.

On the resulting output space the lower bound for $\cL$ is
$\lambda+\inf I$. Intertwining of the groups implies intertwining
of spectral projections by the spectral theorem. For~\eqref{eq:edge}
the output has energy at most $\lambda+d$, proving the vanishing.
\end{proof}

\section{Propagation in the marked coordinate}\label{sec:propagate}

Pass to polar coordinates by the isometry
$h(k)\mapsto r h(rn)$ into $L^2(\R\times S^2,\mathrm dr\,
\mathrm dn)$ with zero extension for $r\le0$. Write this latter
space as $\mathfrak p$. For a smooth window
$\xi\in C_c^\infty((1/2,2))$ let $T_s h=\xi(r/s)r h(rn)$ on
positive radii, extended by zero. On the full radial line put
$D=i\partial_r$ with the first Sobolev domain. Here $r$ in the
extended multiplication operator $\cL=H+r$ is the signed coordinate.
Fourier transformation gives
\begin{equation}\label{eq:translation}
 e^{i\tau\cL}D e^{-i\tau\cL}=D+\tau,\qquad i[\cL,D]=1 .
\end{equation}
The identity concerns the marked coordinate. It makes no positivity
assertion for a commutator on eigenstates of $H$.

Set $p=\gamma+3/2>1/2$. For $0<s\le1$ and every integer $m\ge0$,
\begin{equation}\label{eq:bare}
 \|\partial_r^m T_s F_X\|_{\mathfrak p}
       \le C_m\ax^{m+1}s^{p-m}.
\end{equation}
This follows by scaling $r=s\rho$, including the polar Jacobian.
For the rest of the ordinary completeness proof put
\begin{equation}\label{eq:gain}
 \eta=
 \begin{cases}
 \gamma+1/2,& Q\ne0,\ \gamma>-1/2,\\
 \gamma+3/2,& Q=0\ \text{or for the residual }R_{b,X}.
 \end{cases}
\end{equation}
Thus $\eta>0$. Subtracting the constant term in the neutral sum
gives an extra factor $s$ in~\eqref{eq:bare}. In detail,
$e^{-is\rho n\cdot x_i}-1$ and its scaled derivatives through order
$m$ are bounded by $C_m s\langle x_i\rangle^{m+1}$ on the
window. The same holds for $R_{b,X}$ on shells with $2s\le b$.
The remaining shells cost a constant depending on fixed $b$.
Consequently, as an operator to the space of marked kernels,
\begin{equation}\label{eq:source}
 \|(\partial_r^m T_s F_X)P_L\|\le C_{m,L}s^{1+\eta-m}.
\end{equation}
Here and through the end of the ordinary proof $F_X$ may stand for
the residual with the bounded scalar potential included in $H$.
On every fixed compact positive annulus the corresponding estimates
for radial and angular derivatives of all orders follow directly
from~\eqref{eq:loc}.

\begin{lemma}[One-sided propagation]\label{lem:halves}
Fix $0<\eps<\eta$ and $R_s=s^{-1-\eps}$. For $u\in P_L\cH$ and $t\ge0$,
\begin{equation}\label{eq:retained}
 \|\ind_{\{D\le2R_s\}}T_s Z u_t\|
 \le\|\ind_{\{D\le2R_s-t\}}T_s Zu\|+Cs^{\eta-\eps}\|u\|.
\end{equation}
If $Z_{+,I}u=0$ on an annulus containing the window, then
\begin{equation}\label{eq:fullshell}
 \|\ind_{\{D\ge0\}}T_s Zu_t\|\le Cs^\eta\|u\|,\qquad
 \limsup_{t\to\infty}\|T_s Zu_t\|\le Cs^\eta\|u\|.
\end{equation}
\end{lemma}
\begin{proof}
The Fourier tail of $T_s F_Xu_v$ on $|D|\ge A$, $A\ge0$, has
norm at most $C_m s^{1+\eta}(1+sA)^{-m}\|u\|$, by
\eqref{eq:source} at orders zero and $m$. In the forward equation
\eqref{eq:mild}, a source propagated for time $\tau$ and projected
to $D\le a$ therefore costs at most
\[
 C_m s^{1+\eta}\big(1+s(\tau-a)_+\big)^{-m}\|u\|.
\]
For $a=2R_s$ its integral over $\tau\ge0$ is bounded by
$Cs^{1+\eta}(2R_s+s^{-1})\|u\|$ for $m>1$.
The initial term translates as in~\eqref{eq:translation}.
This proves~\eqref{eq:retained}. For $a=0$ the cost is $Cs^\eta\|u\|$
and the translated initial term tends to zero for fixed $s,u$.

For the other half, solve~\eqref{eq:mild} backwards from $t+T$.
The endpoint $e^{iT\cL}T_s Zu_{t+T}$ tends weakly to zero by the
hypothesis. The integral over $0\le\tau\le T$, projected to $D\ge0$,
converges in norm since the integrand is bounded by
$C_m s^{1+\eta}(1+s\tau)^{-m}\|u\|$. Its norm integral is
$O(s^\eta)\|u\|$. This determines the projected vector by weak
uniqueness and proves both claims.
\end{proof}

\begin{lemma}[Compactness on a fixed annulus]\label{lem:profiles}
Let $\theta$ be a smooth window supported in a compact positive
annulus $I$. Given $\delta>0$, there is a finite-rank orthogonal
projection $P$ on $\hh$ such that for every unit $u\in P_L\cH$
with $Z_{+,I}u=0$,
\begin{equation}\label{eq:profiles}
 \limsup_{t\to\infty}\|((1-P)\otimes1)\theta Z u_t\|<\delta .
\end{equation}
Here $P$ acts on the marked variable alone.
\end{lemma}
\begin{proof}
Use the forward equation on $D\le0$ and the backward equation on
$D>0$ as above, with the fixed window $\theta$. The forward initial
term tends to zero for each $u$. Source propagation times beyond
$M'$ cost at most $C_m(1+M')^{1-m}$, uniformly on the unit ball.
For $0\le\tau\le M'$, before the half-line projections, the profiles
have bounded first derivatives in the radial and angular variables
and common compact radial support. Indeed the factor
$e^{\pm i\tau H}$ acts only on the unmarked variables and the
derivative of $e^{\pm i\tau r}$ costs at most $M'$.

Expand on a larger radial interval in Fourier modes, and on the
sphere in spherical harmonics. Parseval's identity for the first
derivatives bounds the squared tail above frequency $K$ by
$C_{M'}/K^2$, including Hilbert-valued coefficients. Extend the
finitely many retained profiles by zero, apply the respective
half-line projections, restrict to $I$ and undo the polar
identification. Their span works since these operations are
contractive and the original sum is supported in $I$. Choose $M'$
first and then $K$ so the integrated error is less than $\delta$.
Only the time at which the initial term becomes small can depend
on $u$.
\end{proof}

\section{Transfer of the outgoing soft field}\label{sec:transfer}

The proof of~\eqref{eq:fullshell} needs a vanishing asymptotic
kernel. Near the energy edge~\eqref{eq:edge} we have that information
only above $d$. We now arrange that on lower shells the physical field
retains just the part controlled by~\eqref{eq:retained}.

\subsection{Construction and weighted bounds}

Choose a real $\xi\in C_c^\infty((1/2,2))$ with
$\sum_{\ell\in\mathbb Z}\xi(r/s_\ell)^2=1$ for $r>0$,
$s_\ell=2^{-\ell}$. Such a function is obtained by dividing a
covering bump by the square root of its dyadic square sum. Fix a
dyadic transfer scale $\sigma=s_n\le1$. Write
$T_\ell^{\circ}=T_{s_\ell}$ and let $T$ be the column of these maps
for $\ell\ge n$. Thus $T$ is a contraction, and $T^*T=1$ on
$0<r<\sigma$. Introduce
\[
 \kk=\bigoplus_{\ell\ge n}\mathfrak p,\qquad
 \nu|_{\mathfrak p_\ell}=s_\ell,\qquad \omega_e=r\oplus\nu .
\]
The signed coordinate in~\eqref{eq:translation} generates translation
of $D$. The auxiliary energy $\nu$ stays positive on the entire
copy, even where the Fourier cutoff spreads the radial support.

Fuda and Sasaki~\cite[\S~A.4, (A.17)--(A.18)]{FudaSasaki} use the
isometry $(1-C^*C,(2-CC^*)^{1/2}C)$ and the associated squared
displacement identity, with their $T_r$ denoted here by $C$.
For the scalar problem we delay the smooth separation to
$R_s=s^{-1-\eps}$ and use the shell energies $s_\ell$ as weights.
Take $0\le l\le1$ smooth, zero on $(-\infty,1]$ and one on
$[2,\infty)$. With $R_s$ from Lemma~\ref{lem:halves}, define
\begin{equation}\label{eq:transfer}
 \begin{aligned}
 C_\ell&=l(D/R_{s_\ell})T_\ell^{\circ},\qquad
 C=(C_\ell)_{\ell\ge n},\qquad B=C^*C,\\
 j_0&=1-B,\qquad j_1=(2-CC^*)^{1/2}C,\qquad
 jh=(j_0h,j_1h).
 \end{aligned}
\end{equation}
Since $\|C\|\le1$ and $j_1^*j_1=2B-B^2$, we have $j^*j=1$.
Let $\iota h=(h,0)$. The transfer isometry is
\begin{equation}\label{eq:J}
 J=J_\sigma=\Gamma(j):\cH\longrightarrow
      \cH_e=\cH\otimes\Gamma_s(\kk),
 \qquad H_e=H\otimes1+1\otimes\dg(\nu).
\end{equation}
It leaves the matter variables unchanged. In particular $J$ is
bounded on all of $\cH$, including vectors outside $D(N^{1/2})$.
We write $\cQ_e$ for the form domain of $H_e$.

\begin{lemma}\label{lem:weights}
Uniformly in $\sigma$, for $a=0,1/2,-1/2$,
\begin{equation}\label{eq:weights}
 \begin{aligned}
 \|\omega_e^a jh\|&\le C'\|r^a h\|,\qquad
 \|r^a j^*v\|\le C'\|\omega_e^a v\|,\\
 \|\omega_e^a(\iota-j)h\|&\le C'\|\nu^a C h\|.
 \end{aligned}
\end{equation}
Moreover the physical component obeys
\begin{equation}\label{eq:almost}
 \|\sqrt r\,j_0h\|\le(1+C'\sigma^\eps)\|\sqrt r\,h\| .
\end{equation}
\end{lemma}
\begin{proof}
On the support of $T_\ell^{\circ}$ we have $s_\ell/2<r<2s_\ell$.
Summing squares bounds $\nu^a C r^{-a}$, and duality with the
opposite exponent bounds $r^a C^*\nu^{-a}$. These estimates can
first be taken on data away from zero and then extended by closure.
The matrix of $CC^*$ has bandwidth one in the shell index, since
nonadjacent windows have disjoint supports. Its $m$th power is a
contraction of bandwidth $m$. Each of the $2m+1$ diagonals separately
has norm at most one, and conjugation by $\nu^a$ costs at most
$2^{m/2}$ on a diagonal. The coefficients of the binomial series for
$\sqrt{2-z}$ are bounded by a constant times $2^{-m}$.
Summability of $(2m+1)2^{-m/2}$ bounds the conjugated square root.
This proves~\eqref{eq:weights} by~\eqref{eq:transfer}.

For the sharper estimate write $B=\sum B_\ell$ with
$B_\ell=C_\ell^*C_\ell$. Both supports of this block lie in
$(s/2,2s)$, $s=s_\ell$. Fourier differentiation gives
$\|[r,B_\ell]\|\le C'/R_s$, since $r$ commutes through the windows
and the derivative of $l^2(\cdot/R_s)$ is $O(R_s^{-1})$.
On that shell $Y=[\sqrt r,B_\ell]$ solves
$\sqrt r\,Y+Y\sqrt r=[r,B_\ell]$. Integrating the right side between
two factors $e^{-v\sqrt r}$ for $v\ge0$ gives
$\|Y\|\le C'/(\sqrt s R_s)$. It follows that
$\|Y r^{-1/2}\|\le C's^\eps$. Bounded overlap of both input and
output shells bounds the summed commutator by $C'\sigma^\eps$
after the same right multiplication. Now use $\|j_0\|\le1$.
\end{proof}

Summing the estimate with $a=1/2$ over the legs, using contractivity
on the other legs, bounds the total extended field energy form by a
constant times the original field energy form. The same argument for
$j^*$ and commutation with matter show that $J:\cQ\to\cQ_e$ and
$J^*:\cQ_e\to\cQ$ are uniformly bounded. This also holds after free
conjugation. If $\phi_e$ is the field over $\hh\oplus\kk$, we have
\begin{equation}\label{eq:discrepancy}
 (\phi(F_X)\otimes1)J-J\phi(F_X)
     =\phi_e\big((\iota-j)F_X\big)J .
\end{equation}
Indeed $\Gamma(j)$ intertwines creation by $h$ with creation by $jh$,
and likewise for annihilation since $j^*j=1$. The identities hold
on finite sectors and extend by~\eqref{eq:fields} and~\eqref{eq:weights}.

\begin{prop}[Physical energy and channel projection]\label{prop:J}
As $\sigma\downarrow0$, uniformly for unit $w\in P_L\cH$,
\begin{equation}\label{eq:physical}
 \langle Jw,(H\otimes1)Jw\rangle
 \le\langle w,Hw\rangle+o(1).
\end{equation}
For every $M'>0$ there is a constant independent of $\sigma$ such
that, if also $w\in\cR$, then
\begin{equation}\label{eq:missing}
 \|(P_{\cS}\otimes1)Jw\|\le C_{M',L}\sigma^{M'} .
\end{equation}
Here $P_{\cS}$ projects onto the full ordinary channel range.
\end{prop}

\begin{proof}
By~\eqref{eq:almost}, summing the physical energy over the legs costs
a factor at most $(1+C'\sigma^\eps)^2$. The matter form stays
unchanged. For $a=0,-1/2$ the last bound of~\eqref{eq:weights}
is controlled on $F_X$ by $C'\|\ind_{\{r<2\sigma\}}r^a F_X\|$.
This tends to zero uniformly in $X$ by the first two radial tests.
Thus~\eqref{eq:discrepancy} costs $o(1)$ in norm on $w$, by the
extended field estimate and the uniform form bound. This proves
\eqref{eq:physical}.

\smallskip
\noindent\emph{Comparison with a freely moving transfer.}
Put
\[
 \begin{aligned}
 j(\tau)&=e^{-i\tau\omega_e}j e^{i\tau r},&
 J_\tau&=\Gamma(j(\tau)),\\
 U_\tau&=e^{i\tau H_e}J_\tau e^{-i\tau H},&
 \delta_\tau&=\iota-j(\tau).
 \end{aligned}
\]
In the free interaction picture the matter terms commute through $J$,
and the field energies cancel. By~\eqref{eq:discrepancy} the only
remaining term in the form derivative is
\begin{equation}\label{eq:Ud}
 \frac{\mathrm d}{\mathrm d\tau}U_\tau w
   =i e^{i\tau H_e}\phi_e(\delta_\tau F_X)J_\tau e^{-i\tau H}w .
\end{equation}
To justify this equality, pair with an extended form vector and use
the product rule of Section~\ref{sec:marked}. The free evolution on
the extended field is generated by $\dg(\omega_e)$, so the middle
map in that picture is exactly $J$. The estimates for both $J$ and
$J^*$ above apply. The right side of~\eqref{eq:Ud} is a Hilbert
vector, a useful simplification for the scalar interaction.

For $s=s_\ell$ and $\tau\ge0$, the sign of the free translation in
\eqref{eq:translation} gives
\begin{equation}\label{eq:outtail}
 \|C_\ell e^{i\tau r}F_X\|
 \le C_m\ax^{m+1}s^p\big(1+s(R_s+\tau)\big)^{-m}.
\end{equation}
In fact the cutoff applied to $T_\ell^\circ F_X$ after commuting the
phase is $l((D-\tau)/R_s)$, so only $D\ge R_s+\tau$ contributes.
Use~\eqref{eq:bare} and the Fourier tail bound. Since
$\delta_\tau=e^{-i\tau\omega_e}(\iota-j)e^{i\tau r}$, both field
norms in~\eqref{eq:fields} for $\delta_\tau F_X$ are bounded by
$C_m\ax^{m+1}k_\sigma(\tau)$, where
\[
 k_\sigma(\tau)=\sum_{\ell\ge n}
 s_\ell^{p-1/2}\big(1+s_\ell(R_{s_\ell}+\tau)\big)^{-m}.
\]
The weight in $X$ can be placed on $e^{-i\tau H}w$ because $J_\tau$
commutes with it. Equations~\eqref{eq:loc} and~\eqref{eq:weights}
therefore bound the right side of~\eqref{eq:Ud} by
$C_{m,L}k_\sigma(\tau)\|w\|$ for low-energy inputs. For $m>1$,
\[
 \int_0^\infty k_\sigma(\tau)\dd\tau
 \le C_m\sum_{\ell\ge n}s_\ell^{p-3/2+\eps(m-1)}
 \le C_{M'}\sigma^{M'}
\]
where, before summing, we choose $m>1$ with
$\gamma+\eps(m-1)>M'$. The delay $R_s=s^{-1-\eps}$ permits this
choice while $\eps<\eta$ keeps the retained cost
$s^{\eta-\eps}$ summable. Integration in form pairings and
density of the test vectors give
\begin{equation}\label{eq:compare}
 \sup_{\tau\ge0}\|(U_\tau-J)P_L\|\le C_{M',L}\sigma^{M'} .
\end{equation}
The same integrability implies existence of
$U_\infty w=\lim_{\tau\to\infty}U_\tau w$ for $w\in P_L\cH$.

\smallskip
\noindent\emph{Where the comparison lands.}
For every fixed $h\in\hh$,
\begin{equation}\label{eq:strongj}
 \|(j(\tau)-\iota)h\|^2
   =2\|Ce^{i\tau r}h\|^2
   =2\sum_{\ell\ge n}
       \|l((D-\tau)/R_{s_\ell})T_\ell^\circ h\|^2\longrightarrow0 .
\end{equation}
The first equality is the freely rotated identity of
\cite[(A.18)]{FudaSasaki}. Expanding the square gives it directly
from $j_0=1-B$ and $j^*j=1$. Each summand tends
to zero by spectral calculus and the sum is dominated by the
summable squared window norms. Hence $J_\tau v\to v\otimes\Omega_e$
for each fixed $v\in\cH$ by finite sectors and density, where
$\Omega_e$ denotes the auxiliary vacuum. We use this only on a fixed
eigenvector up to a scalar phase.

Test $U_\tau w$ against
$\cW_+(\varphi\otimes W(h)\Omega)\otimes W(g)\Omega_e$ for a
subthreshold eigenvector $\varphi$ and $g\in\kk$. Evolving this test
by $e^{-i\tau H_e}$ gives, up to a norm error tending to zero,
\[
 W_e(e^{-i\tau\omega_e}(h,g))\,J_\tau e^{-i\tau H}\varphi
\]
by~\eqref{eq:ordinary} and~\eqref{eq:strongj}. For any one-body
isometry $a$ and Weyl argument $f$, orthogonal Fock factorization
along $\Ran a$ and its complement yields
\[
 \Gamma(a)^*W_e(f)\Gamma(a)
       =e^{-\|(1-aa^*)f\|^2/2}W(a^*f).
\]
Apply this with $a=j(\tau)$ and $f=e^{-i\tau\omega_e}(h,g)$.
The scalar is independent of $\tau$ and $a^*f=e^{-i\tau r}j^*(h,g)$.
Thus the limiting pairing is a scalar times that of $w$ with
$\cW_+(\varphi\otimes W(j^*(h,g))\Omega)$. It vanishes for
$w\in\cR$. These tests span a dense subspace of
$\cS\otimes\Gamma_s(\kk)$, so $(P_{\cS}\otimes1)U_\infty w=0$.
Equation~\eqref{eq:compare} proves~\eqref{eq:missing}.
\end{proof}

Fuda and Sasaki~\cite[\S\S~A.6--A.8]{FudaSasaki} compare two
splittings using the physical vacuum. Here~\eqref{eq:missing}
controls the projection onto the whole channel
$\cS\otimes\Gamma_s(\kk)$, with unrestricted auxiliary occupation.
This allows us to trace out the transferred field. In the next
section we pull commuting tests back from three copies to obtain
trace-norm compactness of the physical marginals.

\section{Three-copy pullback and completeness}\label{sec:compact}

Suppose the missing space of Section~\ref{sec:channel} exists.
Choose $\sigma_n=2^{-n}$ and $0<d_n<\sigma_n/16$ with
$\lambda+d_n<L$. The definition of the spectral infimum supplies
unit vectors $u^n$ as in~\eqref{eq:edge} with $d=d_n$.
For $u_t^n=e^{-itH}u^n$ define the physical density matrix
$\rho_{n,t}$ by
\begin{equation}\label{eq:marginal}
 \Tr(A\rho_{n,t})
   =\langle J_{\sigma_n}u_t^n,(A\otimes1)J_{\sigma_n}u_t^n\rangle ,
 \qquad A\in\mathcal L(\cH).
\end{equation}
This partial trace has trace one, by expanding in an orthonormal
basis of the auxiliary factor. Positive unbounded observables can
be used by monotone truncation. The field energy and the matter
kinetic energy are uniformly bounded by~\eqref{eq:formnorm}
and~\eqref{eq:weights}. We first fix $n$ and take $t\to\infty$.

\subsection{Control of the soft tail in probability}

We need low-energy approximants with finite mean number. Take
$g\in C_c^\infty((-\infty,L))$ equal to one on
$[\lambda,\lambda+d_n]$ and with $0\le g\le1$. Apply $g(H)$ to
finite-sector form vectors approximating $u^n$ in norm. The Fourier
integral for $g(H)$ preserves $D(N^{1/2})\cap\cQ$ by
\eqref{eq:Npersist}, since its time weight is rapidly decreasing.
One may apply bounded truncations of $N^{1/2}$ under the integral
and then use monotone convergence. Thus we can choose $w^n\in
P_L\cH\cap D(N^{1/2})$ with $\|w^n-u^n\|\le1/n$ and $\|w^n\|\le2$.
No bound uniform in $n$ on $\|N^{1/2}w^n\|$ is needed.

Write $J=J_{\sigma_n}$ here. On a state $w$ of finite mean number
the marked physical kernel after transfer is
\begin{equation}\label{eq:leg}
 Z_{\rm phys}Jw=(j_0\otimes J)Zw .
\end{equation}
This follows by singling out one leg in~\eqref{eq:sector}, ordering
the marked variable first. On any output region for which the
participating input radii are bounded away from zero, the same
identity holds for form vectors by sector truncation and
\eqref{eq:energy}. By~\eqref{eq:transfer},
\[
 j_0=1-T^*T+
 T^*\operatorname{diag}_{\ell\ge n}
       \big(1-l^2(D/R_{s_\ell})\big)T .
\]
The first two terms cancel for $r<\sigma_n$. Since $T^*$ is a
contraction, for $w=w^n$ we have
\[
 \| (N_{<\sigma_n}^{1/2}\otimes1)Jw_t\|^2
 \le \sum_{\ell\ge n}
     \|\ind_{\{D\le2R_{s_\ell}\}}T_\ell^\circ Zw_t\|^2 .
\]
In~\eqref{eq:retained} the squared initial terms in this sum tend
to zero by dominated convergence for fixed $n$, with dominating
sum at most $\|N^{1/2}w\|^2$. The source errors have square-sum
norm at most $C\sigma_n^{\eta-\eps}$. The probability of any boson
in the region is bounded by the mean count. Transfer just the norm
of this nonvacuum projection from $w_t^n$ to $u_t^n$, at cost at
most $1/n$. We obtain
\begin{equation}\label{eq:tiny}
 \limsup_{t\to\infty}
 \left(\Tr\big(\rho_{n,t}\ind_{\{N_{<\sigma_n}\ge1\}}\big)\right)^{1/2}
       \le C\sigma_n^{\eta-\eps}+1/n .
\end{equation}

For $\sigma_n\le r<a$ with fixed dyadic $a\le1/8$ and $\sigma_n<a$,
the input radii contributing to $j_0$ lie in $(\sigma_n/4,4a)$.
Indeed each block of $B$ has its two radii in the same dyadic
window. Hence~\eqref{eq:leg} and contractivity bound the mean in
this region by the input mean in $(\sigma_n/4,4a)$. The windows
meeting that interval are finitely many for fixed $n,a$, have
$s_\ell<8a$, and their supports lie above $\sigma_n/16>d_n$.
Lemma~\ref{lem:edge} and~\eqref{eq:fullshell} thus give
\begin{equation}\label{eq:small}
 \limsup_{t\to\infty}\Tr\big(\rho_{n,t}N_{[\sigma_n,a)}\big)
   \le C\sum_{s_\ell<8a}s_\ell^{2\eta}\le C'a^{2\eta}.
\end{equation}
On any fixed positive window $\theta$, $\theta j_0=\theta$ for
large $n$. Then~\eqref{eq:leg} shows that the marked-variable bound
\eqref{eq:profiles} is unchanged by the transfer on the other legs.

\subsection{Finite-dimensional approximation of the physical marginal}

Choose dyadic $a_m\downarrow0$ with $a_m\le1/8$, and $A_m\uparrow\infty$
with $A_m>1$. Let $0\le\theta_m\le1$ be smooth, equal to one on
$[a_m,A_m]$ and supported in $[a_m/2,2A_m]$. Use
Lemma~\ref{lem:profiles} with error $1/m$ to choose $P_m$ for
this window. The projection is common to all sufficiently large
$n$, though the time needed in the estimate can depend on $n$.
On the physical one-boson space use the isometry
\begin{equation}\label{eq:copies}
 i_m h=\big(\theta_m h,\,
   \ind_{\{r<a_m\}}\sqrt{1-\theta_m^2}\,h,\,
   \ind_{\{r>A_m\}}\sqrt{1-\theta_m^2}\,h\big)
              \in\hh\oplus\hh\oplus\hh .
\end{equation}
The squared multipliers sum to one. Write $I_m=\Gamma(i_m)$ including
the identity on matter. This use of three copies allows the smooth
window and the two tails to be tested by commuting projections.

On the enlarged physical space take the product projection $G_m$
specified as follows.
\begin{itemize}
\item Require the second and third copies to be in the vacuum.
A boson in either of these copies requires one in the corresponding
original region, as is seen sector by sector from~\eqref{eq:copies}.
The low probability is bounded by~\eqref{eq:tiny} squared and
\eqref{eq:small} with $a=a_m$. The high probability is at most
$C/A_m$ by the field energy bound.
\item In the first copy require all bosons to belong to $\Ran P_m$
and their total number to be at most $K_m$. The expected number
outside $\Ran P_m$ is
\[
 \|((1-P_m)\theta_m\otimes1)Z_{\rm phys}J_{\sigma_n}u_t^n\|^2 .
\]
Its time limsup is at most $1/m^2$ for large $n$ by the preceding
window estimate. The full mean in the first copy is at most
$C/a_m$ by its support and~\eqref{eq:energy}. Choose $K_m$ with
$C/(a_m K_m)\le1/m$.
\item On matter use a finite-rank projection of squared error at most
$1/m$. In fact~\eqref{eq:loc} and~\eqref{eq:formnorm} give a common
bound on the expectation of $-\Delta_X+|X|^2$. This operator has
finite-dimensional low spectral spaces by the Hermite basis and
finite internal multiplicity. Its spectral cutoffs work since both
isometries commute with matter.
\end{itemize}
All three tests together have finite-dimensional range. The
probability discarded by the product is at most the sum of the
individual losses. Let $F_m$ be the orthogonal projection in $\cH$
onto $I_m^*\Ran G_m$. It has finite rank. For each $v\in\cH$,
\begin{equation}\label{eq:pullback}
 \|(1-F_m)v\|
 \le\|v-I_m^*G_m I_m v\|
 \le\|(1-G_m)I_m v\| .
\end{equation}
Thus the same probability bounds hold for $F_m$ after tracing out
the transfer space. The use of the range projection here avoids
assuming that $I_m^*G_m I_m$ is a projection.

Choose $t_n\ge n$ large enough to attain the limsup bounds in
\eqref{eq:tiny}, \eqref{eq:small} and the squared profile estimates
within $1/n$ for the first $n$ tests for which the stated scale
separations hold. Every fixed test eventually qualifies.
Writing $\rho_n=\rho_{n,t_n}$, we obtain
\[
 \limsup_{n\to\infty}\Tr((1-F_m)\rho_n)
 \le C a_m^{2\eta}+C/A_m+1/m^2+2/m\longrightarrow0 .
\]
For a density matrix $\rho$ and a projection $F$,
$\|\rho-F\rho F\|_1\le2\sqrt{\Tr((1-F)\rho)}$ by factoring the
two error terms through $\rho^{1/2}$ and using Hilbert--Schmidt
Cauchy--Schwarz. A diagonal subsequence on the finite-dimensional
compressions is therefore Cauchy in trace norm. Denote its limit by
$\rho\ge0$, $\Tr\rho=1$.

\subsection{Conclusion of Theorem A}

Because $\cR$ reduces $H$, each $u_{t_n}^n$ lies in $\cR\cap P_L\cH$.
Equation~\eqref{eq:missing} implies $\Tr(P_{\cS}\rho)=0$.
By~\eqref{eq:physical},
\[
 \Tr((H+C_0)\rho)\le
  \liminf_{n\to\infty}\Tr((H+C_0)\rho_n)\le\lambda+C_0
\]
along the subsequence, using bounded increasing truncations of
$H+C_0$. Since $H|_{\cR}\ge\lambda$, the spectral measure of $\rho$
is supported at $\lambda$. Its trace is one, so there is a nonzero
vector in $\ker(H-\lambda)\cap\cR$. Yet $\lambda<\Sigma$ puts that
eigenspace in $\cB\subset\cS$ by~\eqref{eq:ordinary} with $h=0$.
This contradiction gives $P_{<}\cH\subset\cS$. Intertwining gives
exactly~\eqref{eq:ontoA}.

For the incoming comparison use $u_{-t}$ for $t\ge0$, replace $D$
by $-D$ in the projections and transfer, and reverse the free phases.
Then the translation of the new marked coordinate is again by $+t$.
The estimates on the source, energy and spectral support are
unchanged. This proves Theorem~\ref{thm:A} in both directions.
The proof applies in full to $R_{b,X}$ with $U_b$ for fixed $b$,
using its own exterior threshold for now.

\section{What energy localization controls}\label{sec:number}

Two consequences clarify the difference between a probability
estimate and a bound on the number form. We state them separately
from the completeness argument to make their logical role explicit.

\begin{prop}\label{prop:energytail}
For every $\gamma>-1$ in~\eqref{eq:model}, including the singular
regime, each fixed $u\in P_L\cH$ satisfies
\begin{equation}\label{eq:energytail}
 \lim_{a\downarrow0}\ \sup_{t\in\R}
       \|\dg(r\ind_{\{r<a\}})^{1/2}u_t\|=0 .
\end{equation}
\end{prop}
\begin{proof}
The limits in Lemma~\ref{lem:edge} agree on overlaps, giving a
kernel $Z_+u$ with $\|\sqrt r Z_+u\|\le C_L\|u\|$ by weak lower
semicontinuity on annuli and exhaustion. In the backward half of
the proof of Lemma~\ref{lem:halves} retain the weak endpoint
$e^{-it\cL}T_s Z_+u$. Use~\eqref{eq:bare} and localization in
both halves at $D=0$. Integration of the source now costs
$Cs^{p-1}$, so
\[
 \sup_{t\ge0}\|T_s Zu_t\|
 \le\|T_s Zu\|+\|T_s Z_+u\|+Cs^{p-1}\|u\|.
\]
The sum of the squares times $s$ over dyadic $s<2a$ tends to zero.
For the two kernels this follows from finite weighted norm, and for
the source from $2p-1>0$. The dyadic square partition controls
the left side of~\eqref{eq:energytail}. Use the incoming limit for
$t\le0$.
\end{proof}

\begin{prop}\label{prop:number}
Under Theorem~\ref{thm:A}, for each $u\in P_{<}\cH$,
\begin{equation}\label{eq:prob}
 \lim_{a\downarrow0}\ \sup_{t\in\R}
       \|\ind_{\{N_{<a}\ge1\}}u_t\|=0 .
\end{equation}
Nevertheless if $E<\Sigma$ is an eigenvalue and $0<c<\Sigma-E$,
then $\ind_{[E,E+c]}(H)\cH$ contains vectors of infinite mean number.
\end{prop}
\begin{proof}
For $t\to+\infty$ a coherent channel vector based on an eigenvector
$\varphi$ is approximated in norm by $W(h_t)e^{-itH}\varphi$
by~\eqref{eq:ordinary}. Take $h$ supported away from zero. For $a$
small the Weyl operator acts only on the complementary modes.
The soft nonvacuum projection tends strongly to zero on $\varphi$,
by finite sectors and dominated convergence. This proves the
positive-time tail estimate by density on the full range $\cS$.
On compact time intervals strong convergence is uniform on the
compact orbit segment. The incoming argument treats negative times
for $u\in P_{<}\cH$ by Theorem~\ref{thm:A}.

If the indicated spectral space were contained in $D(N^{1/2})$,
the closed graph theorem would bound $N^{1/2}$ there by a constant
$C$. For each $n\ge1$ choose a unit smooth mode $h$ supported in
$[c/(4n),c/(2n)]$. Take a normalized eigenvector $\varphi$ at $E$ and
put $v_m=\cW_+(\varphi\otimes h^{\otimes m})$ for $m=n-1,n$.
Intertwining places both vectors in the given interval. Differentiating
\eqref{eq:cov} in the scalar matrix element for $v_{n-1},v_n$ with
test $zh$, in both real directions at zero, gives
\[
 \lim_{t\to\infty}
 \langle e^{-itH}v_{n-1},a(h_t)e^{-itH}v_n\rangle=\sqrt n .
\]
For each fixed $n$ the second derivatives are uniformly bounded
as in Lemma~\ref{lem:edge}, and the channel derivative is the
one-mode lowering formula. But the left side has modulus at most
$C$ for every $n$. The contradiction proves the assertion. Such
vectors belong to every $D(H^m)$ and retain infinite mean number at
each finite time by~\eqref{eq:Npersist}. By~\eqref{eq:energy} the
divergence is below every positive radius.
\end{proof}

\subsection*{A consequence on a dense class}
The following weighted estimate illustrates what additional moment
control is available after Theorem~\ref{thm:A}. The counting argument
in Section~\ref{sec:poisson} needs only the positive-time probability
estimate on the full channel in the proof of Proposition~\ref{prop:number}.

Under Theorem~\ref{thm:A}, let $0\le\beta<2\eta$. Variation of
constants at a fixed final radius $0<a\le1/2$, with~\eqref{eq:source}
summed over dyadic shells, gives for $u\in P_L\cH$
\begin{equation}\label{eq:weighted}
 \begin{aligned}
 \|\dg(r^{-\beta}\ind_{\{r<a\}})^{1/2}u_t\|
 &\le\|\dg(r^{-\beta}\ind_{\{r<a\}})^{1/2}u\|\\
 &\quad+C_L|t|a^{1+\eta-\beta/2}\|u\|.
 \end{aligned}
\end{equation}
One can first work above a lower cutoff and then take monotone
limits. The radius may in particular be chosen as $(1+t)^{-\alpha}$
at large positive times.

For a subthreshold eigenvector $\varphi$, $Z_{+,I}\varphi=0$ on
each positive annulus. Indeed smearing the fixed marked kernel times
$e^{itr}$ gives a Hilbert-valued Fourier transform tending to zero
in norm, by approximation in $L^1$ by simple functions. The remaining
physical evolution is unitary up to a phase. Thus~\eqref{eq:fullshell}
gives $\|T_s Z\varphi\|\le C_\varphi s^\eta$. For
$v=\cW_+(\varphi\otimes W(h)\Omega)$ with smooth annular $h$, the
error in approximating $e^{-itH}v$ by $W(h_t)e^{-itH}\varphi$
decays faster than any power also in form norm. The first vector
has uniformly bounded operator graph norm by intertwining and the
finite second energy moment of the coherent vector. For the second,
write $H\varphi=E\varphi$. By~\eqref{eq:translate}, for $y\in\cQ$,
\[
 q_H(y,W(h_t)\varphi)=\big\langle y,W(h_t)
 \big(E+\phi(rh_t)+\|\sqrt r h_t\|^2+
 2\operatorname{Re}\langle F_X,h_t\rangle\big)\varphi\big\rangle .
\]
The representing vector is uniformly bounded by~\eqref{eq:fields},
the annular support of $h$ and the uniform bound on $\|F_X\|$.
Form representation gives $W(h_t)\varphi\in D(H)$ with uniformly
bounded graph norm. For the difference $x$ of the two vectors,
$\|x\|_{\cQ}^2\le\|x\|\,\|(H+C_0)x\|$ now transfers the rapid
Hilbert norm decay of Section~\ref{sec:channel} to the form norm.

For $s$ so small that the shell misses $h$, at $t\ge s^{-\delta}$
this bounds $\|T_s Z e^{-itH}v\|$ by
$C s^\eta+O_m(s^{m\delta-1/2})$ by~\eqref{eq:energy}. For earlier
positive times solve~\eqref{eq:mild} backwards from $s^{-\delta}$,
at additional cost $Cs^{p-\delta}$ by~\eqref{eq:bare} at order zero
using the uniform bound $|F_X(k)|\le C r^\gamma|\chi(k)|$.
Since $\eta\le p$, choose $\delta>0$ with $p-\delta>\beta/2$ and
then $m$ with $m\delta-1/2>\beta/2$. Weighted square summation proves
\begin{equation}\label{eq:dense}
 \lim_{a\downarrow0}\ \sup_{t\ge0}
 \|\dg(r^{-\beta}\ind_{\{r<a\}})^{1/2}e^{-itH}v\|=0 .
\end{equation}
To get a dense class inside $P_{<}\cH$, apply smooth compactly
supported energy filters below $\Sigma$ to finite sums of these
vectors. In their Fourier integrals, negative evolution times of
the form $t-\tau<0$, $t\ge0$, cost at most
$C|\tau|a^{p-\beta/2}$ beyond the time-zero norm, by the same bare
estimate. Rapid Fourier decay preserves~\eqref{eq:dense}, and
Theorem~\ref{thm:A} gives density. Proposition~\ref{prop:number}
explains the limitation on extending such a moment estimate by norm
approximation.

\section{The singular scalar monopole}\label{sec:singular}

Assume from now on that $Q\ne0$ and $-1<\gamma\le-1/2$.
At the critical exponent the source on each small shell has norm
of order $s$. Propagation for a time of order $s^{-1}$ then costs
order one per shell. The extra power in~\eqref{eq:source} is lost.
We first give a direct eigenvector test and then remove the leading
source in the comparison dynamics.

\subsection{Absence of Fock eigenvectors at every energy}

Suppose $H\psi=E\psi$ with $\|\psi\|=1$. Choose a nonnegative,
nonzero $h\in C_c^\infty(\{k:1<|k|<2\})$ and set
\[
 h_s(k)=s^{-\gamma-2}h(k/s),\qquad
 h_{s,\tau}(k)=e^{-i\tau r/s}h_s(k),\qquad 0<s<1 .
\]
For every $\tau$, the squared norm is $s^{-2\gamma-1}\|h\|^2$.
It tends to $a=\|h\|^2$ at criticality and to $a=0$ otherwise.
The supports shrink to zero, so $h_{s,\tau}\rightharpoonup0$.
By~\eqref{eq:weakweyl},
$A_s(\tau)=\langle\psi,W(h_{s,\tau})\psi\rangle$ tends to the
same positive constant $e^{-a/2}$ for all $\tau$.

Use~\eqref{eq:Wderivative} with $t=\tau/s$. The eigenvector phases
cancel, giving for $0<T<\pi/4$
\begin{equation}\label{eq:eigentest}
 \begin{aligned}
 A_s(T)-A_s(0)
    &=i\int_0^T\langle\psi,W(h_{s,\tau})B_s(\tau,X)\psi\rangle\dd\tau,\\
 B_s(\tau,X)&=\frac{2}{s}\operatorname{Re}\langle F_X,h_{s,\tau}\rangle .
 \end{aligned}
\end{equation}
Changing variables $k=sy$ cancels every power of $s$ in $B_s$.
The factors $\chi(sy)$ and $e^{isy\cdot x_i}$ tend pointwise to
one, and all are bounded independently of $X,s,\tau$. Hence by
dominated convergence $B_s(\tau,X)$ converges strongly as a
multiplication operator to
\[
 B(\tau)=2Q\int |y|^\gamma h(y)\cos(\tau |y|)\dd^3y .
\]
This has the strict sign of $Q$ throughout $[0,T]$.
The integral in~\eqref{eq:eigentest} thus tends, including its
prefactor, to $i e^{-a/2}\int_0^T B(\tau)\dd\tau\ne0$,
whereas the left side tends to zero. This contradiction uses
neither spatial moments of $\psi$ nor an excited-state resolvent
bound. In particular no assumption on $\Sigma$ is needed here.

\subsection{Compensation and the common threshold}\label{sec:compensation}

Use the objects of~\eqref{eq:split}. The displacement has
$\int r|f_b|^2\dd^3k=c_b<\infty$, but
$\int |f_b|^2\dd^3k=\infty$. On an annulus above a lower cutoff it
is a legitimate Weyl argument. The absolute inner products of two
such coherent vacua are $\exp(-\|f_{b,\kappa}-f_{b,\kappa'}\|^2/2)$,
where $f_{b,\kappa}=\ind_{\{r>\kappa\}}f_b$. These do not tend to
one for arbitrary pairs of cutoffs decreasing to zero. No choice of
scalar phases supplies a static Fock limit.

The potential $U_b$ is bounded and real, with
\[
 \|U_b\|_\infty\le c_b+
                 2\sup_X\|F_X/\sqrt r\|\sqrt{c_b}.
\]
For two positive scales $b,c$ the difference $d=f_b-f_c$ vanishes
near zero and belongs to $\hh$. Translation as
in~\eqref{eq:translate} gives the genuine unitary equivalence
\begin{equation}\label{eq:unitary}
 H_b=W(d)H_c W(-d).
\end{equation}
Indeed the field changes by $-rd$, and the scalar contribution is
$\|\sqrt r d\|^2-2\operatorname{Re}\langle R_{c,X},d\rangle$,
which equals $U_b-U_c$. The unitary preserves all exterior matter
supports. Also $c_b=O(b^{2\gamma+2})\to0$, and~\eqref{eq:fields}
gives
\begin{equation}\label{eq:formlimit}
 |q_{H_b}[v]-q_H[v]|\le o(1)\|(H+C_0)^{1/2}v\|^2 .
\end{equation}
At every fixed exterior radius the shifted infimum is independent
of $b$ by~\eqref{eq:unitary}. Taking infima in the two-sided bound
\eqref{eq:formlimit} identifies it with that for $H+C_0$. Thus
$H_b$ has threshold $\Sigma$. Since $R_{b,X}$ satisfies
\eqref{eq:gain}--\eqref{eq:source} with the neutral gain, the proof
of Theorem~\ref{thm:A} applies. In particular for
$\cS_b=\Ran\cW_{b,+}$ we have
\begin{equation}\label{eq:componto}
 \ind_{(-\infty,\Sigma)}(H_b)\cH\subset\cS_b .
\end{equation}

\subsection{A finite-time Weyl displacement}

Write $f_{b,t}=e^{-itr}f_b$ inside convergent pairings. The bounds
$|\sin(tr)|\le |t|r$ and
$|e^{-itr}-1|\le\min(2,|t|r)$ ensure convergence of both the
phase and the displacement in~\eqref{eq:modifier}.
With a common lower cutoff the product formula is
\[
 M_{b,\kappa}(t)=W(-f_{b,\kappa})W(e^{-itr}f_{b,\kappa}).
\]
This product converges strongly to $M_b(t)$, uniformly on compact
time intervals on each vector. We claim in form duality that
\begin{equation}\label{eq:moving}
 \begin{aligned}
 M_b(t)^*H M_b(t)-iM_b(t)^*\dot M_b(t)&=H_b+V_b(t,X),\\
 V_b(t,X)&=2\operatorname{Re}\langle R_{b,X},f_{b,t}\rangle .
 \end{aligned}
\end{equation}
To see the cancellation, use $f_{b,\kappa}$ throughout the split,
including $g_{b,\kappa}=rf_{b,\kappa}$ and the corresponding
constant and potential. The first Weyl factor conjugates $H$ to
the cutoff version of $H_b$. For $W_t=W(e^{-itr}f_{b,\kappa})$,
\[
 iW_t^*\dot W_t=W_t^*\Hf W_t-\Hf
       =\phi(e^{-itr}g_{b,\kappa})+\|\sqrt r f_{b,\kappa}\|^2 .
\]
Thus the derivative cancels the change of free energy and leaves
the translated residual field. Passing to zero cutoff is justified
by convergence in the weighted norm $\|\sqrt r\,\cdot\|$ of the
shifts, by~\eqref{eq:fields} and by convergence of the finite-time
displacements in $\hh$. More explicitly one can integrate the
comparison derivative with a fixed reference evolution $e^{-itH_b}$.
The extra cutoff form difference tends to zero uniformly on compact
time intervals against form vectors since $M_{b,\kappa}(t)$ and its
adjoint are uniformly form bounded there. The remaining multiplier
converges uniformly by weighted Cauchy--Schwarz. This gives the
integrated identity with~\eqref{eq:moving} without applying a
singular Weyl operator.

The multiplier is bounded uniformly in $X,t$ for fixed $b$. It
also satisfies, for any integer $m>2\gamma+3$,
\begin{equation}\label{eq:short}
 |V_b(t,X)|\le C_{b,m}\ax^{m+1}(1+|t|)^{-(2\gamma+3)} .
\end{equation}
On a smooth dyadic shell $s\ll b$ the radial integral including
volume costs $s^{2\gamma+3}$, since the residual gains $s$ and
$f_b$ has power $\gamma-1$. Scaling and $m$ integrations by parts
bound the contribution by
$C_{b,m}\ax^{m+1}s^{2\gamma+3}(1+s|t|)^{-m}$. Summing on either
side of $s=|t|^{-1}$ gives~\eqref{eq:short}. The finitely many
remaining shells decay to arbitrary order. Crucially $2\gamma+3>1$.

\subsection{Existence of the two comparison limits}

Put $T_b(t)=e^{itH}M_b(t)e^{-itH_b}$. Formula~\eqref{eq:moving}
gives
\begin{equation}\label{eq:comparisond}
 \begin{aligned}
 \dot T_b(t)&=i e^{itH}M_b(t)V_b(t,X)e^{-itH_b},\\
 \frac{\mathrm d}{\mathrm dt}T_b(t)^*
   &=-i e^{itH_b}V_b(t,X)M_b(t)^*e^{-itH}.
 \end{aligned}
\end{equation}
The integrated identities extend by density because the multipliers
are bounded. Equations~\eqref{eq:loc} and~\eqref{eq:short} give
norm integrability of the first derivative on compact subthreshold
spectral spaces of $H_b$. For the second derivative they give the
same on $P_L\cH$, since $M_b(t)$ commutes with matter.

For the first limit we also need all of $\cS_b$. On a coherent
channel over an eigenvector $\varphi$ of $H_b$ with smooth annular
test $h$, the evolved vector is $W(h_t)e^{-itH_b}\varphi$ up to
a rapidly decreasing norm error by Section~\ref{sec:channel}.
The multiplier is uniformly bounded on that error. On the main
term it is integrable by localization of $\varphi$ since the Weyl
operator commutes with $X$. Density and unitarity therefore give
the isometric limits
\begin{equation}\label{eq:two}
 \begin{aligned}
 J_b^+v&=\lim_{t\to\infty}T_b(t)v & &(v\in\cS_b),\\
 w_b(u)&=\lim_{t\to\infty}T_b(t)^*u & &(u\in P_L\cH).
 \end{aligned}
\end{equation}
In particular $\wtW_b=J_b^+\cW_{b,+}$ exists as claimed in
\eqref{eq:modified}. The notation $J_b^+$ denotes this comparison
limit, distinct from the transfer $J_\sigma$.

\subsection{Surjectivity below ionization}\label{sec:surjection}

For $u\in P_L\cH$ the obstruction is the component of $w_b(u)$
orthogonal to $\cS_b$. We can bound this component as $b\downarrow0$,
whereas surjectivity is needed at every fixed $b$.
First we show that the closed range $J_b^+\cS_b$ is independent of
$b$. With $d=f_b-f_c$ as in~\eqref{eq:unitary}, $W(d)$ maps
$\cB_c$ onto $\cB_b$. It also takes $\cS_c$ onto $\cS_b$, since
in~\eqref{eq:ordinary} its commutation phase with $W(h_t)$ tends
to one by weak convergence of $h_t$. Further,
\begin{equation}\label{eq:scale}
 M_b(t) W(d)
   =e^{-2i\operatorname{Im}\langle f_{b,t},d\rangle}
          M_c(t)W(e^{-itr}d).
\end{equation}
Indeed with a common cutoff below the support of $d$ commute
$W(d)$ to the left past the rotating factor in the product for
$M_b(t)$. Combining the two static factors and separating the two
rotating ones gives no additional phase, since $f_b,f_c$ are
pointwise real multiples of the same profile. This proves
\eqref{eq:scale} after removing the cutoff. The displayed phase
tends to one because $\overline{f_b}d\in L^1$.
Now~\eqref{eq:unitary}, \eqref{eq:cov} for $H_c$ and~\eqref{eq:scale}
give, for each $v\in\cB_c\otimes\cF$,
\[
 J_b^+W(d)\cW_{c,+}v
       =J_c^+\cW_{c,+}(1\otimes W(d))v .
\]
The right-hand Weyl operator is onto. Denote the common range by
$\mathcal T$.

Take a unit $u\in P_L\cH$, and choose $L<L'<\Sigma$. We show that
$w_b(u)$ in~\eqref{eq:two} lies at a distance tending to zero from
$\cS_b$. The shift $z_t=(e^{-itr}-1)f_b$ satisfies
$\|\sqrt r\,z_t\|\le2\sqrt{c_b}$ for all $t$. Translating the form
of $H_b$ changes the linear field by $-rz_t$ in its argument and
adds $\|\sqrt r z_t\|^2-2\operatorname{Re}\langle R_{b,X},z_t\rangle$
in the conjugation $M_b(t)H_bM_b(t)^*$. Thus~\eqref{eq:formlimit}
and~\eqref{eq:fields} give
\begin{equation}\label{eq:uniformform}
 \sup_t |q_{M_b(t)H_bM_b(t)^*}[v]-q_H[v]|
       \le\delta_b\|(H+C_0)^{1/2}v\|^2,\qquad \delta_b\to0 .
\end{equation}
There is no unweighted bound required on $z_t$ as $t\to\infty$.

For precision, put $A=H+C_0$. In the form coordinates of $A$,
the other shifted form is $1+D_{b,t}$ with
$\|D_{b,t}\|\le\delta_b$. Its inverse in the original Hilbert
space is $A^{-1/2}(1+D_{b,t})^{-1}A^{-1/2}$, uniformly close in
norm to $A^{-1}$. On a common lower spectral half-line every
continuous compactly supported energy function is uniformly
approximable by polynomials in the shifted inverse, by adjoining
the endpoint zero to the inverse variable. Take such a function
equal to one on $\sigma(H)\cap(-\infty,L]$ and zero on
$[L',\infty)$. Functional calculus then gives
\begin{equation}\label{eq:leak}
 \lim_{b\downarrow0}\sup_t
   \|\ind_{[L',\infty)}(H_b)M_b(t)^*e^{-itH}u\|=0 .
\end{equation}
At fixed $b$ take $t\to\infty$ in the adjoint comparison
\eqref{eq:two}. Since $e^{itH_b}$ preserves the spectral projection,
the norm of the component of $w_b(u)$ above or at $L'$ is at most
the supremum in~\eqref{eq:leak}. The component below $L'$ belongs
to $\cS_b$ by~\eqref{eq:componto}. Letting $b\downarrow0$ gives
$\dist(w_b(u),\cS_b)\to0$. For fixed $b$ and every $v\in\cS_b$,
unitarity of $T_b(t)$ gives
\[
 \|u-J_b^+v\|=\lim_{t\to\infty}\|T_b(t)^*u-v\|=\|w_b(u)-v\|.
\]
Consequently $\dist(u,\mathcal T)=\dist(w_b(u),\cS_b)$ for
\emph{each} $b$. Independence of the closed range now gives
$u\in\mathcal T$. Exhausting $L<\Sigma$ proves
$P_{<}\cH\subset\mathcal T$.

\subsection{Channel dynamics and spectral type}\label{sec:spectral}

For every fixed $s$, the product formula, first above a lower
cutoff, gives the cocycle identity
\begin{equation}\label{eq:cocycle}
 M_b(T)^*M_b(T+s)=e^{-iT\Hf}M_b(s)e^{iT\Hf}.
\end{equation}
The right side is the phase of $M_b(s)$ times the Weyl operator
with argument $e^{-iTr}(e^{-isr}-1)f_b$. Also
\begin{equation}\label{eq:forced}
 M_b(s)e^{-is\Hf}=e^{-isK_b},\qquad K_b\ge0 .
\end{equation}
At cutoff $\kappa$ this follows by conjugating $\Hf$ by
$W(-f_{b,\kappa})$. The shifted forms converge in relative form
norm by~\eqref{eq:fields}. As in~\eqref{eq:uniformform}, this gives
convergence of compactly supported continuous functions of the
generators. For the exponential, first insert a continuous high-energy
cutoff and then remove it on a dense set of form vectors using their
uniformly bounded shifted energies. Unitarity extends the strong
limit to all vectors. Alternatively, positivity is seen directly
from the form
\[
 q_{K_b}[v]=\int r\|a(k)v+f_b(k)v\|^2\dd^3k.
\]

In $e^{-isH}\wtW_b v$ put $t=T+s$ in~\eqref{eq:modified} and split
$M_b(T+s)$ by~\eqref{eq:cocycle}. The residual Weyl operator moves
to the outgoing field by~\eqref{eq:cov} for $H_b$. More explicitly
with $H_{{\rm ch},b}^{0}=H_b|_{\cB_b}\otimes1+1\otimes\Hf$, the
limit is
\[
 e^{-isH}\wtW_b v
   =\wtW_b(1\otimes M_b(s))e^{-isH_{{\rm ch},b}^{0}}v
   =\wtW_b e^{-is\widetilde H_{{\rm ch},b}}v .
\]
The last step uses~\eqref{eq:forced}. This identifies the energy
projection on the channel side. Together with the range inclusion
of Section~\ref{sec:surjection} it proves~\eqref{eq:ontoB}.

We next prove that $K_b$ is purely absolutely continuous. Split
the modes at $r=\kappa>0$, dividing the constant $c_b$ by the same
integral over the two regions. On the high modes the resulting
operator is unitarily equivalent to the free energy by the static
displacement $-f_{b,\kappa}$. The free energy on its nonvacuum
sectors is purely absolutely continuous. Indeed for a Lebesgue null
set the condition that the sum of the radii belong to that set
has measure zero by Fubini in one radius. Tensoring this part with
the low-mode evolution preserves absolute continuity, by convolution
of spectral measures on product vectors and density.

It follows that the spectral projection of $K_b$ on any null set
is dominated by
\[
 E_\kappa=
 |W(-f_{b,\kappa})\Omega_{>\kappa}\rangle
 \langle W(-f_{b,\kappa})\Omega_{>\kappa}|\otimes1_{\le\kappa}
\]
in the high and low factorization. For a vector empty below some
fixed $a>0$, and $\kappa<a$, the norm of this projection applied
to it is at most its norm times
$\exp(-\|\ind_{\{\kappa<r<a\}}f_b\|^2/2)$ by the vacuum overlap
on the intervening shell. This tends to zero because
$\int_0^a r^{2\gamma}\dd r$ diverges at zero. Such vectors are
dense, hence $E_\kappa\to0$ strongly. Every null-set projection
vanishes. The first factor of $\widetilde H_{{\rm ch},b}$ is pure
point, so its sum with $K_b$ is an orthogonal sum of translates of
an absolutely continuous operator. Intertwining and surjectivity
prove the spectral assertion below ionization.

\subsection{The counting law}\label{sec:poisson}

For a unit $u\in P_{<}\cH$ write $u=J_b^+v$ with $v\in\cS_b$ a
fixed unit vector. Then
\begin{equation}\label{eq:approx}
 \|e^{-itH}u-M_b(t)e^{-itH_b}v\|\longrightarrow0 .
\end{equation}
For any $a(t)\downarrow0$, the probability of a boson below $a(t)$
in $e^{-itH_b}v$ tends to zero. Indeed, the positive-time part of
the proof of~\eqref{eq:prob} applies to the full ordinary range
$\cS_b$. On each smooth annular coherent channel the free Weyl
operator eventually misses the region, leaving just the soft tail
of a fixed Fock eigenvector.

Let $P_0(t)$ project onto the vacuum in $0<r<a(t)$. The normalized
projection of $e^{-itH_b}v$ by $P_0(t)$ is thus within $o(1)$ in
norm of that vector. It factors as the soft vacuum times a unit
vector in the remaining variables. After applying $M_b(t)$ the soft
factor is coherent with argument
\[
 z_{<}(t)=\ind_{\{r<a(t)\}}(e^{-itr}-1)f_b .
\]
Formula~\eqref{eq:exponential} gives exact probabilities
$e^{-\|z_{<}(t)\|^2}\|z_{<}(t)\|^{2n}/n!$. For any orthogonal
projection $P$ the difference of its expectations in two unit
vectors is bounded by twice their norm distance. Apply this to
all count events at once and use~\eqref{eq:approx}. This proves
the total-variation assertion with parameter $\|z_{<}(t)\|^2$.
The same convergence holds for any fixed density matrix supported
below ionization, by its spectral decomposition and dominated
convergence of the weighted sum of total-variation errors.

Take $a(t)=t^{-\alpha}$ with $0<\alpha<1$ for positive time.
Fix $b,c>0$ first. Once $|t|^{-\alpha}<\min\{b,c,r_\chi\}$, both
scale cutoffs and $\chi$ equal one on the ball, so the parameters
agree there. The angular integral gives $4\pi$, and the squared
displacement contributes the other factor of two. Thus
\begin{equation}\label{eq:parameter}
 \begin{aligned}
 \mu_t&=8\pi Q^2\int_0^{t^{-\alpha}}(1-\cos(tr))r^{2\gamma}\dd r\\
 &=8\pi Q^2 t^{-(2\gamma+1)}
            \int_0^{t^{1-\alpha}}(1-\cos v)v^{2\gamma}\dd v .
 \end{aligned}
\end{equation}
At $\gamma=-1/2$ the integral up to one is finite, and integration
by parts bounds $\int_1^R\cos(v)\dd v/v$ uniformly in $R$. This
leaves $(1-\alpha)\log t+O(1)$. For $-1<\gamma<-1/2$ the integrand
is $O(v^{2\gamma+2})$ at zero and $O(v^{2\gamma})$ at infinity, so
the limit $I_\gamma$ is finite and positive. This proves
\eqref{eq:growth}. We retain the exact mean in~\eqref{eq:law},
since a relative asymptotic for a diverging mean alone need not
preserve total variation. The Poisson probability of each fixed finite
initial segment tends to zero, and~\eqref{eq:law} transfers this
conclusion to the physical count. At the same time
\[
 \|\sqrt r\,z_{<}(t)\|^2
 \le4\int_{r<a(t)} |g_b(k)|^2/r\dd^3k\longrightarrow0 .
\]
For incoming states we use the negative-time comparison and the
incoming ordinary channel. The bound in~\eqref{eq:short} is even in
time, and the commutation phases again tend to one. With radius
$|t|^{-\alpha}$ the comparison parameter is even in $t$.
This completes the proof of Theorem~\ref{thm:B}.

\section*{Scope of the finite checks}

The accompanying \texttt{verify.py} checks a radial commutator on
affine profiles, retaining a negative direction on the full grid.
It tests signed evolution and the ground-state pull-through identity
with the occupation boundary term in four finite Nelson models.
Further examples check Fock transfer through degree five, the
complementary vacuum factor for a complex isometry, and a three-copy
pullback with a traced spectator. The script also tests Weyl phases,
forced displacements, Poisson convolution and radial quadratures
in the logarithmic and power regimes. These finite tests do not
establish the counting law. The continuum domain estimates, limits
and completeness arguments are analytic and independent of the script.

\section*{AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}